\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,tikz}
\usetikzlibrary{arrows.meta,decorations.pathreplacing}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp unique continuation for scalar conductivity equations},pdfauthor={Mingchang Liu}}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\e}{\varepsilon}
\newcommand{\dd}{\,d}
\newcommand{\Hh}{\mathcal H}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\divg}{div}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title{Sharp unique continuation for scalar conductivity equations}
\author{Mingchang Liu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For positive scalar conductivities in dimension at least three, we
characterize the concave moduli of continuity $\omega$ that guarantee weak
unique continuation. The criterion is divergence of $\int_0^1 dr/\omega(r)^2$.
If $\omega(\theta r)\le C\theta^\delta\omega(r)$ for some $\delta>0$
and $0<\theta,r\le1$, the same test
characterizes strong unique continuation. In particular, the sharp
H\"older exponent is $1/2$. For the converse we construct a solution
that vanishes on a half-space by transferring a decaying wave between
two transverse directions at successively higher frequencies.
This also gives failure of Runge approximation on a smooth domain
diffeomorphic to a ball.
\end{abstract}

\section{Introduction}
Can a solution of the scalar conductivity equation
\begin{equation}\label{eq:pde}
                    \divg(\gamma\nabla u)=0
\end{equation}
vanish on one side of a plane and be nonzero on the other?
For a positive half-H\"older coefficient the answer is no
\cite[Theorem~1.2]{Liu}. We show that in dimension three and higher the
answer changes as soon as the exponent drops below one half.
Among the moduli $\sqrt r\,(\log(e/r))^\beta$, the change occurs
as $\beta$ increases past $1/2$.

Let $\Omega\subset\R^n$ be connected and open. Throughout,
$\gamma$ is real, scalar and locally bounded above and below by positive
constants. Solutions belong to $H^1_{\rm loc}(\Omega)$ and satisfy
\eqref{eq:pde} weakly. Weak unique continuation means that vanishing
on a nonempty open set forces $u=0$ throughout $\Omega$. Strong
unique continuation means that the same conclusion follows if,
at some $x_0\in\Omega$, we have
\[
           \int_{B_r(x_0)} |u|^2\,dx=O(r^N)
                     \qquad\text{for every }N>0 .
\]

Let $\omega$ be continuous, nondecreasing and concave on $[0,1]$, zero
at zero and positive elsewhere. Write $\gamma\in C^\omega_{\rm loc}$
if $|\gamma(x)-\gamma(y)|\le C\omega(|x-y|)$ for $|x-y|\le1$,
with $C$ allowed to depend on a compact subset containing both points.
We write $C^\omega(\R^n)$ when a single constant works globally.
\begin{theorem}\label{th:main}
Let $\Omega\subset\R^n$ be connected and open, $n\ge3$, and
let $\omega$ be a concave modulus as above. Set
\[
                         I(\omega)=\int_0^1\frac{dr}{\omega(r)^2}.
\]
If $I(\omega)=\infty$, equation \eqref{eq:pde} has weak unique continuation
for every locally uniformly elliptic scalar $\gamma\in C^\omega_{\rm loc}(\Omega)$.
It has strong unique continuation if
\begin{equation}\label{eq:modulus-upper-scaling}
 \omega(\theta r)\le C_0\theta^\delta\omega(r)
    \qquad(0<\theta,r\le1)
\end{equation}
for some $C_0,\delta>0$.

If $I(\omega)<\infty$, there are a conductivity $\gamma\in C^\omega(\R^n)$
with $1/2\le\gamma\le3/2$ and a nonzero solution of \eqref{eq:pde}
on $\R^n$ which vanishes in a half-space. The coefficient can be taken
$C^1$ off its bounding hyperplane, with
$\|\gamma-1\|_\infty$ arbitrarily small.
\end{theorem}

For $\omega(r)=r^\alpha$, $0<\alpha\le1$, the integral diverges precisely for
$\alpha\ge1/2$. For $\omega(r)=\sqrt r\,(\log(e/r))^\beta$
near zero, it diverges precisely for $\beta\le1/2$. Both families
satisfy \eqref{eq:modulus-upper-scaling} for all such $\alpha$ and all real $\beta$.
Only the behavior near zero matters, so the logarithmic moduli may
be extended by a constant past a sufficiently small radius.

\paragraph{Prior work.}
In the plane, even bounded measurable uniformly elliptic coefficients
admit strong continuation \cite{Alessandrini2D}. In higher dimensions
the distinction between a scalar and a matrix is essential. The
Lipschitz theory for matrices includes the frequency estimates of
Garofalo and Lin \cite{GL}. Miller \cite{Miller} and Mandache
\cite{Mandache} constructed anisotropic examples with a zero region.
Jeznach \cite[Theorem~1.1 and \S1.1]{Jeznach} treats matrices under
an Osgood condition and additional hypotheses, and discusses the
separate question for scalar H\"older coefficients.
For Carleman estimates with divergence-form errors see Koch and
Tataru \cite{KT}. Tarama \cite{Tarama} used a weight adapted to
the coefficient modulus in elliptic Cauchy uniqueness.
For scalars the endpoint result of \cite{Liu} follows here by taking
$\omega(r)=\sqrt r$.

In version~2, Chen, Jiang, Liu and Tao \cite[Appendix~B.2]{CJLT} sketch a
construction in a toroidal collar for proposed fractional Sobolev
counterexamples to inverse uniqueness. They steer three Fourier modes at angles close to $120^\circ$,
reduce the end errors exponentially and remove them by solving moment
equations with polynomial loss and squaring the error at each step.
Their estimates on the size and thickness of the layers already
suggest the exponent $1/2$ for continuation. Appendix~B.2 of
version~3 of \cite{CJLT} gives a different proposal.

We implement this strategy with two orthogonal modes in a flat
slab, keep the coefficient $C^1$ across every finite seam and vary
the frequency increments to accommodate a prescribed modulus.
In the linearized equation each control frequency produces at most
two output frequencies.
Four exponential moments suffice to prescribe the desired outgoing
correction and to cancel all inward waves. This gives an exact
transition with uniform bounds as the frequency ratio tends to one.

\paragraph{Why the same integral occurs twice.}
At wavelength $r$, a coefficient perturbation of size $\omega(r)$
turns a wave through a right angle in distance comparable to
$r/\omega(r)$. We choose the relative frequency change comparable to $\omega(r)$
so that the perturbation can offset the mismatch between the two
waves. The wavelength then decreases by about $r\omega(r)$.
The cost per unit decrease of wavelength is therefore comparable
to $\omega(r)^{-2}$. In the opposite direction a Carleman weight
with slope $p$ absorbs the coefficient error at scale $|x|/p$.
The reciprocal slope solves a scalar differential equation whose
time to reach zero is controlled by the same integral.

We prove the continuation estimates first. Sections~\ref{sec:block}
and~\ref{sec:iterate} give the converse. Section~\ref{sec:apps}
shows how infinitely many independent boundary voltages can miss
a change in the interior even though the full boundary maps differ,
and how approximation by global solutions
can fail even on a smooth domain diffeomorphic to a ball.

\section{Continuation for a divergent integral}\label{sec:positive}
Assume $I(\omega)=\infty$. We adapt the argument of \cite[\S2]{Liu}.
We choose the slope of the weight to match the smoothing error of $\gamma$. The
integral condition ensures that the slope remains finite on every annulus.
The additional scaling condition keeps it bounded all the way to the center.

Translate the center to zero and fix a ball $B_{2R}\Subset\Omega$ with
$2R<1$. All coefficient bounds below refer to this ball. Put
\[
 s=-\log r,\qquad s_0=-\log R,\qquad b=\frac{n-2}{2},
 \qquad U=r^b u.
\]
With cylinder measure $ds\,d\theta$,
\begin{equation}
 r^{b+2}\Delta u=(\partial_s^2+\Delta_{S^{n-1}}-b^2)U.
\end{equation}
At scale $r/p$ the relative error of smoothing $\gamma$ is of order
$\omega(r/p)$. In the weighted equation this costs $p\omega(r/p)$.
The factorization below gains $\sqrt{p'}$, so we choose $p'$ to be a
large multiple of the squared cost. For $A>0$ to be fixed, let
\begin{equation}
 p'=Ap^2\omega(e^{-s}/p)^2,\qquad p(s_0)=\tau,
 \qquad \varphi(s)=\int_{s_0}^s p(t)\,dt,
 \qquad w(s)=\omega(e^{-s}/p(s)).
\end{equation}
Here $\tau\ge1+b$ will tend to infinity after $A$ is fixed. As long as the
solution exists, $p\ge\tau$ and
\begin{equation}\label{eq:modulus-small-slope}
       0\le p'/p^2=Aw^2\le A\omega(1/\tau)^2.
\end{equation}

\paragraph{A negative-norm estimate.}
On a finite interval of existence, extend $p$ constantly at both ends to the
whole real line. It is bounded and Lipschitz. Take $\tau$ so large that
$0\le p'\le p^2/4$, and define
\[
 \|h\|_{X_p}^2=\|\partial_s h\|_2^2+
              \|\nabla_{S^{n-1}}h\|_2^2+\|ph\|_2^2
\]
on the full cylinder. Write $X_p'$ for its dual. These are norms equivalent to the usual $H^1$ and $H^{-1}$ norms for each fixed extension of $p$. All estimates below use $X_p$ and its dual directly.

For a spherical eigenvalue $\lambda$, put
$\mu=(\lambda+b^2)^{1/2}$. On that mode the conjugated operator factors as
\[
 e^\varphi(\partial_s^2-\mu^2)e^{-\varphi}
       =(\partial_s-p-\mu)(\partial_s-p+\mu)=Q_1Q_2.
\]
Integration by parts gives
\begin{align}
 \|Q_1^*h\|_2^2
   &=\|h'\|_2^2+\|(p+\mu)h\|_2^2-\int p'|h|^2\,ds,
       \notag\\
 \|Q_2v\|_2^2
   &=\|v'\|_2^2+\|(p-\mu)v\|_2^2+\int p'|v|^2\,ds.
       \notag
\end{align}
The first identity controls the modewise $X_p$ norm with a constant
independent of $\mu$ and of the range of $p$. It also proves that $Q_1^*$
has closed range in $L^2(\R)$. The orthogonal complement of its range is
the distributional $L^2$ kernel of $Q_1$, which is zero. A nonzero solution
is a constant multiple of $\exp(\int(p+\mu))$ and grows at positive infinity.
Thus $Q_1^*$ is onto. Solving $Q_1^*h=Q_2v$ and using duality, then summing
over spherical modes, yields
\[
 \|Q_2v\|_2\le C_n
 \|e^\varphi(\partial_s^2+\Delta_{S^{n-1}}-b^2)e^{-\varphi}v\|_{X_p'}.
\]
In this formula $Q_2=\partial_s-p+\sqrt{-\Delta_{S^{n-1}}+b^2}$.
On the original interval $Ap^2w^2=p'$ and $Aw^2\le1/4$.
In particular
\[
 Aw^2\lambda\le Aw^2\mu^2
 \le \tfrac12(\mu-p)^2+2p'.
\]
Thus even for modes with $\mu$ close to $p$, the second identity
controls the angular derivative with weight $\sqrt A\,w$.
Summing gives
\begin{equation}\label{eq:modulus-free-estimate}
 \sqrt A\,Y(v)\le C_n
 \|e^\varphi(\partial_s^2+\Delta_{S^{n-1}}-b^2)e^{-\varphi}v\|_{X_p'},
\end{equation}
where
\[
 Y(v)^2=\|w\partial_s v\|_2^2+
        \|w\nabla_{S^{n-1}}v\|_2^2+\|pwv\|_2^2.
\]
This holds for functions compactly supported in the chosen interval.
No derivative of $w$ is used. Density extends it from smooth functions to
compactly supported $H^1$ functions.

\paragraph{Absorbing the coefficient error.}
Let $\eta$ be a nonnegative smooth unit-integral kernel supported in the
unit ball, and set
\[
 \rho(x)=\frac{|x|}{p(-\log|x|)},\qquad
 \kappa(x)=\int\eta(y)\gamma(x-\rho(x)y)\,dy.
\]
The averaging stays inside $B_{2R}$. Since
$|\nabla\rho|=1/p+p'/p^2\le1$ for large $\tau$, differentiation of the
averaging kernel, with its mean zero used to subtract $\gamma(x)$, gives
\begin{equation}\label{eq:modulus-smoothing}
 |\gamma/\kappa-1|\le C_\gamma w,
 \qquad r|\nabla\kappa|\le C_\gamma pw.
\end{equation}
Positivity preserves the ellipticity bounds. These estimates require no
derivative of $\gamma$. Only the values of $p$ near the support of the test
function enter here, inside the original interval where $p$ is $C^1$.

In distributions,
\begin{equation}\label{eq:modulus-division}
 \kappa^{-1}\divg(\gamma\nabla f)
 =\Delta f+\divg((\gamma/\kappa-1)\nabla f)
       +\gamma\kappa^{-2}\nabla\kappa\cdot\nabla f.
\end{equation}
Define the conjugated operator
\[
 \mathcal L_\varphi v
 =e^\varphi r^{b+2}\kappa^{-1}
       \divg\bigl(\gamma\nabla(r^{-b}e^{-\varphi}v)\bigr).
\]
To estimate the two error terms in \eqref{eq:modulus-division}, pair
against a cylinder test $h$. The corresponding Euclidean test is
$r^{-b}e^\varphi h$. The radial factors in the two gradients are
$v_s+(b-p)v$ and $h_s+(b+p)h$. Their product contributes $r^{-2b-2}$,
which cancels the polar volume factor $r^n$, since $2b+2=n$.
The divergence error is therefore bounded by $C_\gamma Y(v)\|h\|_{X_p}$.
For the drift term, \eqref{eq:modulus-smoothing} gives the same bound,
using $p|h|$ in $X_p$. Consequently
\[
 \|\mathcal L_\varphi v-
 e^\varphi(\partial_s^2+\Delta_{S^{n-1}}-b^2)e^{-\varphi}v\|_{X_p'}
       \le C_\gamma Y(v).
\]
Choose $A$ large enough to absorb this error in
\eqref{eq:modulus-free-estimate}. Then take $\tau$ so large that
$A\omega(1/\tau)^2\le1/4$ and $1/\tau+1/4\le1$.
By \eqref{eq:modulus-small-slope} these choices ensure both
$p'\le p^2/4$ and $|\nabla\rho|\le1$. We conclude that
\begin{equation}\label{eq:modulus-rough-estimate}
                 Y(v)\le C\|\mathcal L_\varphi v\|_{X_p'},
\end{equation}
with $C$ independent of $\tau$ and of the largest value of $p$.

For later use, take a radial cutoff $\chi=\chi(s)$ whose first derivative
is uniformly bounded. Since $u$ solves the original equation,
\[
 \divg(\gamma\nabla(\chi u))
       =\divg(\gamma u\nabla\chi)+\gamma\nabla\chi\cdot\nabla u.
\]
Pair the right side against $\kappa^{-1}r^{-b}e^\varphi h$.
If $\chi$ changes on bands $J$, the resulting bound is
\begin{equation}\label{eq:modulus-cutoff}
 \|\mathcal L_\varphi(e^\varphi\chi U)\|_{X_p'}
       \le C\sum_J e^{\max_J\varphi}\|U\|_{H^1(J\times S^{n-1})}.
\end{equation}
The factors $p$ from differentiating the exponential, and $pw$ from
differentiating $1/\kappa$, are paired with $p|h|$ in $X_p$.
Thus \eqref{eq:modulus-cutoff} contains no extra factor $\sup_Jp$.

\paragraph{Weak continuation.}
The slope exists at every finite $s$. Indeed, $z=1/p$ satisfies
$z'=-A\omega(e^{-s}z)^2$, and monotonicity gives
\begin{equation}\label{eq:modulus-ode-comparison}
 \int_{z(s)}^{1/\tau}\frac{dv}{\omega(v)^2}\le A(s-s_0).
\end{equation}
The divergence of $I(\omega)$ prevents $z$ from reaching zero
at a finite time. The ordinary local existence theorem applies while
$z>0$, since a concave modulus is locally Lipschitz away from zero.

Suppose that $u$ vanishes in a ball about the center. Let the outer cutoff
rise from zero to one inside $(s_0,s_1)$ and put the inner cutoff inside this zero region.
Fix a target band $s_2<s<s_3$ with $s_2>s_1$ where $\chi=1$.
Concavity supplies the lower bound
\[
       p\omega(e^{-s}/p)\ge\omega(1)e^{-s_3}
       \qquad(s_2\le s\le s_3).
\]
Applying \eqref{eq:modulus-rough-estimate} and
\eqref{eq:modulus-cutoff}, with no inner error, yields
\[
 \|U\|_{L^2((s_2,s_3)\times S^{n-1})}
 \le C_{s_3}e^{\varphi(s_1)-\varphi(s_2)}
             \|U\|_{H^1((s_0,s_1)\times S^{n-1})}.
\]
Since $\varphi(s_2)-\varphi(s_1)\ge\tau(s_2-s_1)$, letting
$\tau\to\infty$ gives zero on the target band. This enlarges the zero
ball within the chosen coordinate ball. A chain of such balls proves
weak continuation on the connected domain.

\paragraph{Strong continuation.}
Under \eqref{eq:modulus-upper-scaling}, the same computation improves
\eqref{eq:modulus-ode-comparison} to
\[
 \int_{z(s)}^{1/\tau}\frac{dv}{\omega(v)^2}
       \le AC_0^2\int_{s_0}^{\infty}e^{-2\delta t}\,dt<\infty.
\]
Thus $p$ is bounded on the whole half-cylinder for every fixed $\tau$;
write $P_\tau=\sup p<\infty$. In particular
$\varphi(s)\le P_\tau(s-s_0)$.

Now let $u$ have an infinite-order $L^2$ zero at the center. An inner
cutoff changing on $(S,S+1)$ produces an error in
\eqref{eq:modulus-cutoff} bounded by
$C e^{\varphi(S+1)}\|U\|_{H^1((S,S+1)\times S^{n-1})}$.
Caccioppoli on a slightly larger annulus, together with infinite-order
vanishing, implies that this $H^1$ norm is $O(e^{-NS})$ for every $N>0$.
First let $S\to\infty$ with $\tau$ fixed. The inner error tends to zero.
The preceding outer comparison then applies, and letting $\tau\to\infty$
gives local vanishing. Weak continuation completes the proof.

\paragraph{A limitation of the weight.}
Divergence of $I(\omega)$ alone need not bound $p$ at infinity.
Indeed, if $z=1/p$ had a positive limit $a$, its differential equation
would give
\[
 A\int_0^{ae^{-s_0}}\omega(r)^2\,\frac{dr}{r}
   \le A\int_{s_0}^\infty\omega(e^{-s}z(s))^2\,ds
   \le 1/\tau .
\]
Both this integral and $I(\omega)$ can diverge for a concave modulus.
Take $b_1=2$, $b_{j+1}=\exp(2b_j^2)$ and
$\omega(r)=\inf_{j\ge1}(b_j^{-1}+b_jr)$. The infimum is concave,
increasing and continuous at zero. On
$[(b_jb_{j+1})^{-1},b_j^{-2}]$ we have
\[
                        b_j^{-1}\le\omega(r)\le 2b_j^{-1}.
\]
For the lower bound, earlier lines have intercept at least $b_j^{-1}$
and later ones have slope at least $b_{j+1}$.
These disjoint intervals each contribute at least a fixed positive
amount to both integrals. Thus the linear bound on $\varphi$ used to
remove the inner cutoff can fail even when weak continuation holds.

\section{An exact transition between two frequencies}\label{sec:block}

The elementary wave $e^{-t}\cos X$ is harmonic. We want it to emerge
from a slab as a multiple of $e^{-(1+\e)t}\cos Y$, with $Y$ measured
on a scale shorter by a factor $1+\e$. The coefficient must be scalar
and must return to one at both ends. Exact agreement on the two free
half-cylinders will let us concatenate the slabs without solving
another boundary problem.

Write $\T=\R/(2\pi\mathbb Z)$ with probability measure. For a small $\e>0$ set $\mu=1+\e$ and use
\[
       \nabla_\mu=(\partial_t,\partial_X,\mu\partial_Y),\qquad
       \Delta_\mu=\partial_t^2+\partial_X^2+\mu^2\partial_Y^2
\]
on $\R\times\T^2$. These are Euclidean operators in scaled coordinates. We take solutions even in each angle and odd under $(X,Y)\mapsto(X+\pi,Y+\pi)$. The scalar coefficient is even in each angle and invariant under the same translation. Write $A=\cos X$, $B=\cos Y$. The allowed modes $\cos(jX)\cos(mY)$ have $j,m\ge0$, $j+m$ odd, and masses
\[
           r_{jm}=(j^2+\mu^2m^2)^{1/2}.
\]
We call a mode indexed by $(j,m)$ a row. The first two masses are $1,\mu$. All others are at least $\sqrt 5$.

\begin{lemma}\label{lem:transition} For all sufficiently small $\e$, one can choose $D\asymp\e^{-1}$, a scalar coefficient $\gamma=1+b$ with $b$ supported in $0\le t\le D$ and $\norm{b}_{C^1}\le C\e$, and a solution of $\divg_\mu(\gamma\nabla_\mu u)=0$ such that
\[
   u=e^{-t}A\quad(t\le0),\qquad
   u=c_\e e^{-D}e^{-\mu(t-D)}B\quad(t\ge D),
   \qquad C^{-1}\le c_\e\le C .
\]
The $H^1$ norm of the solution between the ends is bounded by a fixed power of $\e^{-1}$. All constants here are independent of $\e$.

\end{lemma}

The proof has three steps. A slowly varying coefficient rotates the
two lowest modes. Propagation through the free end intervals makes
the unwanted reflected and transmitted waves exponentially small. We cancel their linear contributions in two free
layers, then repeat with a quadratically smaller error.

\subsection{A weighted inverse}
Put $\gamma=1+b$ in the symmetry class above. Fix a bound $B_0$ for $\norm{b}_\infty/\e$ and take a fixed $K>2B_0+3$. Put $\lambda=1-K\e$. For small $\e$ this lies strictly between zero and one. With $L_\gamma=-\divg_\mu(\gamma\nabla_\mu)$, the equation $L_\gamma w=g+\divg_\mu F$ in the specified sector has a unique solution with $e^{\lambda t}w\in H^1$ whenever the right side has the indicated finite norm, and
\begin{equation}
 \norm{e^{\lambda t}w}_{H^1}
 \le C\e^{-1}\big(\norm{e^{\lambda t}g}_2+\norm{e^{\lambda t}F}_2\big).
 \label{inverse}
\end{equation}
Indeed, conjugate by $e^{\lambda t}$ and test against the real conjugated unknown $v$. The first-order cross terms cancel. The form on $v$ is
\[
 \int\gamma\big(|\nabla_\mu v|^2-\lambda^2|v|^2\big)
 \ \ge\ c\e\norm{v}_{H^1}^2,
\]
by the angular gap $r_{jm}\ge1$ and the choice of $K$. The transformed right side has the required dual bound. The form is bounded on $H^1$, so Lax--Milgram gives \eqref{inverse}.
By symmetry, the weak equation against tests in this sector implies the full equation when the forcing has the same symmetry. On either free half-cylinder the weighted correction can contain only outgoing, exponentially decaying modes.
Indeed the free solutions in a row of mass $r$ are combinations of
$e^{rt}$ and $e^{-rt}$. The weight excludes the second on the left and
the first on the right, since $\lambda<1\le r$. In particular the
correction cannot change the incident wave.

On an interval of length $O(1/\e)$ adjoining $0$, the weights $e^{\lambda t}$ and $e^t$ are uniformly comparable. This observation keeps errors measured relative to the small wave at the far end under control.

For later use take orthonormal cosine modes, with $\phi_0=1$, $\phi_j=\sqrt2\cos(j\,\cdot)$ for $j>0$, and set
\[
 \norm{H}_{\Hh}^2=\sum_{j+m\ \mathrm{odd}} r_{jm}|H_{jm}|^2.
\]
This norm on traces is uniformly equivalent to $H^{1/2}$. At any section $t=t_*$, the norm of $e^{\lambda t_*}w(t_*)$ in $\Hh$ is bounded by $C\norm{e^{\lambda t}w}_{H^1}$ by the trace inequality. The free decaying continuation of a trace has Dirichlet energy equal to its squared $\Hh$ norm.

\subsection{Turning the two lowest modes}
Use the slow variable $s=\e t$ on $0\le t\le D_0=1/\e$. Take controls supported in $1/4<s<3/4$ and set
\[
 Q(s,X,Y)=a(s)\cos(2X)+b_2(s)\cos(2Y)+c(s)\cos X\cos Y,\qquad
 \gamma=1+\e Q.
\]
Seek a leading profile $e^{-t}V$ with $V=v_1(s)A+v_2(s)B$. After division by $\e e^{-t}$, the leading terms of the divergence
for this profile are
\[
 -2\partial_sV-2v_2 B+\nabla_{X,Y}Q\cdot\nabla_{X,Y}V .
\]
Setting the projections on $A$ and $B$ equal to zero gives
\begin{equation}
 2v'=\left[\begin{pmatrix}a&c/2\\c/2&b_2\end{pmatrix}-
                 \begin{pmatrix}0&0\\0&2\end{pmatrix}\right]v.
 \label{slow}
\end{equation}
For instance, $2\sin(2X)\sin X=\cos X-\cos(3X)$, while
$\sin^2X\cos Y$ projects to $B/2$. Thus the projection of $\nabla_{X,Y}Q\cdot\nabla_{X,Y}V$ onto the two cosines is the first matrix acting on $v$. The shift of the second mass contributes $-2v_2$.

Choose a smooth nonvanishing path from $(1,0)$ to $(0,e^{-s})$ that agrees with the first expression up to $s=1/3$ and with the second from $s=1/2$ on. A smooth quarter turn with a positive radial factor suffices. To realize this path, put $\mathbf h=2v'+(0,2v_2)$ and take the first matrix in \eqref{slow} equal to
\[
      \frac{\mathbf h v^\top+v\mathbf h^\top}{|v|^2}
        -\frac{(\mathbf h\cdot v)vv^\top}{|v|^4}.
\]
It is symmetric, sends $v$ to $\mathbf h$, and vanishes on both prescribed ends. We will tune one parameter to remove the slowest decaying
mode $A$ on the right. Once we retain the whole $B$ component,
all remaining modes have mass at least $\sqrt5$. Without this gap the $O(\sqrt\e)$ error below would be too large
to start the quadratic iteration, which requires $E_0\ll\e$.

Add $\tau\chi(s)$ to $c$, with a nonzero nonnegative smooth bump $\chi$ supported in $(1/2,3/4)$. For the trajectory from $(1,0)$,
\[
 \left.\partial_\tau v_1(1)\right|_{\tau=0}
       =\tfrac14\int_0^1\chi(s)e^{-s}\dd s>0 .
\]
On a fixed small interval of $\tau$ about zero, $v_2(1)$ stays strictly positive. Choose $B_0$ above the supremum of $\norm Q_\infty$ on this interval with a margin of at least one. Fix $K>2B_0+3$ at this point
and only then take $\e$ small.

Let $P^\perp$ be the projection onto all remaining modes and define
\[
 H=(-\Delta_{X,Y}-1)^{-1}P^\perp
             (\nabla_{X,Y} Q\cdot\nabla_{X,Y}V),\qquad
 u_{\rm a}=e^{-t}(V+\e H).
\]
Here $H$ has finite Fourier support, is smooth and vanishes outside the control interval. Extend the trajectory by \eqref{slow} with zero controls on both sides. Then $u_{\rm a}$ is exactly free outside that interval. In $e^t\divg_\mu(\gamma\nabla_\mu u_{\rm a})$ the coefficient of $\e$ is
\[
 -2\partial_s V-2v_2B+(1+\Delta_{X,Y})H
                         +\nabla_{X,Y}Q\cdot\nabla_{X,Y}V=0 .
\]
The remaining terms are uniformly $O(\e^2)$, since $\mu^2=1+2\e+\e^2$ and a $t$ derivative of $Q$ contributes $\e$. Thus $\norm{e^{\lambda t}L_\gamma u_{\rm a}}_2\le C\e^{3/2}$. By \eqref{inverse} there is an exact solution $u=u_{\rm a}+w$ with $\norm{e^{\lambda t}w}_{H^1}\le C\sqrt\e$. It depends continuously on $\tau$ by uniform coercivity and continuous variation of the data and the form.

At $D_0$ the coefficient of $A$ multiplied by $e^{D_0}$ is therefore $v_1(1)+O(\sqrt\e)$, uniformly on the parameter interval. It has opposite signs at two fixed small opposite choices of $\tau$. Choose a zero. The normalized coefficient of $B$ stays in a fixed positive interval. On the left the incident mode is unchanged.

In the free intervals of length $D_0/4$ adjoining the two ends, the left outgoing modes decay at least as $e^{-t_{\rm out}}$, and on the right the remaining unwanted modes decay at least as $e^{-\sqrt5 t_{\rm out}}$, with $t_{\rm out}$ the distance toward the end. Indeed the parameter has removed the right $A$-mode, and we keep the entire
right $B$-coefficient as the transmitted amplitude. The remaining
right modes gain a factor at most $e^{-(\sqrt5-1)D_0/4}$ relative to
$e^{-t}$, and the reflected waves gain $e^{-D_0/2}$ relative to
the incident wave. By the trace estimate at $D_0/4$ and $3D_0/4$, the two errors at $0,D_0$, multiplied respectively by $1,e^{D_0}$, have total $\Hh$ norm at most $C e^{-c/\e}$. The exponentially small tails still have to be removed exactly.

\subsection{Four moments for a single angular control}
The later corrections may reintroduce the right $A$-mode. We therefore
need a construction that works for every outgoing mode, including those
of lowest mass.

Let $z$ increase outwards from either end $t_*$. Interchange the angular
axes on the right so that the carrier always depends on $X$. Thus
\[
 u_0=Ue^{\kappa q z}\phi_1(X),\qquad
 \nabla=(\partial_z,q\partial_X,p\partial_Y),\qquad
 \begin{array}{c|crrr}
         & z&q&p&\kappa\\\hline
  \text{left}&t_*-t&1&\mu&1\\
  \text{right}&t-t_*&\mu&1&-1
 \end{array}
\]
The existing unwanted tail is $Z=\sum H_{jm}e^{-r_{jm}z}\phi_j(X)\phi_m(Y)$, with $r_{jm}^2=q^2j^2+p^2m^2$ in these coordinates. On the left this includes any reflected wave in the incident angular
mode. On the right we omit the carrier row $(1,0)$ from $Z$.
Put $E=\norm H_{\Hh}/|U|$.

For $0<d\le1$ we construct a real coefficient change $\beta$ supported in the middle half of $0<z<d$ and a field $v$ satisfying
\begin{equation}
 \Delta v=-\divg(\beta\nabla u_0),\qquad
 v=0\quad(z\le0),\qquad v=-Z\quad(z\ge d).
 \label{correction}
\end{equation}
The bounds we need are
\begin{equation}
     \norm\beta_{C^1}\le C d^{-8} E,\qquad
     \norm v_{H^1(\R\times\T^2)}\le C d^{-8}|U| E .
     \label{bounds}
\end{equation}
An angular control generally affects two rows. Its longitudinal profile
will prescribe one outgoing coefficient, annul the other and kill both
inward waves. Figure~\ref{fig:layers} shows why the last two conditions
are useful.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.9cm,y=.85cm,font=\small,>={Stealth[length=5pt]}]
\fill[black!7] (0,0) rectangle (8,1);
\fill[black!24] (2.667,0) rectangle (4,1);
\fill[black!15] (4,0) rectangle (6,1);
\foreach \a/\b in {0/-0.90,-0.90/-1.46,-1.46/-1.82,-1.82/-2.04,
            8/8.90,8.90/9.46,9.46/9.82,9.82/10.04}{
  \draw[black!55] (\a,0) rectangle (\b,1);
  \fill[black!40] ({0.75*\a+0.25*\b},0) rectangle ({0.25*\a+0.75*\b},1);}
\draw (0,0) rectangle (8,1);
\draw[->] (-3.9,0)--(11.9,0) node[right] {$t$};
\foreach \x/\l in {-2.2/{-L},0/0,4/{D_0/2},8/{D_0},10.2/{D_0+L}}
  {\draw (\x,0)--(\x,-0.08); \node[below] at (\x,-0.08) {$\l$};}
\node at (1.15,.5) {free}; \node at (7,.5) {free};
\node at (3.33,.5) {turn}; \node at (5,.5) {$\tau\chi$};
\node[above] at (4,1.04) {$\gamma=1+\e Q$};
\foreach \x in {-1.15,9.15} \node[above] at (\x,1.04) {corrections};
\draw[->,thick] (-3.9,.5)--(-2.28,.5) node[midway,above] {$A$};
\draw[->,thick] (10.28,.5)--(11.9,.5) node[midway,above] {$B$};
\begin{scope}[shift={(0,-3)}]
\fill[black!7] (-2.4,0) rectangle (0,1.4);
\fill[black!22] (2,0) rectangle (6,1.4);
\draw[dashed] (0,0)--(0,1.55) (8,0)--(8,1.55);
\draw[->] (-2.4,0)--(11.5,0) node[right] {$z$};
\foreach \x/\l in {0/0,2/{d/4},6/{3d/4},8/d}
  \node[below] at (\x,0) {$\l$};
\node at (-1.2,1) {old slab}; \node at (-1.2,.42) {$v=0$};
\node at (4,1) {control $\beta$}; \node at (4,.42) {four moments};
\node at (9.7,1) {outgoing tail};\node at (9.7,.42) {$Z+v=0$};
\end{scope}
\end{tikzpicture}
\caption{Top, rotation between the two carriers and the successive
corrections at both ends, before translation. Bottom, one layer in
the outward coordinate $z$. The two-row control cancels the unwanted
tail beyond the layer without changing the field on the old slab.
Widths are schematic.}\label{fig:layers}
\end{figure}

First use one control $f(z)\cos(lX)\cos(mY)$, with $l+m$ even. It produces only the rows $j=|l-1|,l+1$ with the same $m$, counting repeated rows once. For $l=0$ there is only the row $j=1$. For one such row put $r=r_{jm}$, let $P$ be the coefficient of $\phi_j(X)\phi_m(Y)$ in $\cos(lX)\cos(mY)\phi_1(X)$ and write $\sigma=1$ for $l=j+1$, $\sigma=-1$ for $l=j-1$. In the constant row $j=0$ the choice of $\sigma$ is immaterial. Here $1/(2\sqrt2)\le P\le1$. The row equation is
\[
 v_{jm}''-r^2 v_{jm}=-U P e^{\kappa q z}
                  \big(\kappa q f'+q^2(1+\sigma j)f\big).
\]
Indeed $\Delta u_0=0$, so only $\nabla\beta\cdot\nabla u_0$
remains in the divergence. The $X$ derivative contributes
$l\sin(lX)\sin X=\tfrac l2(\cos((l-1)X)-\cos((l+1)X))$,
which gives the factor $1+\sigma j$. Put $M_\xi(f)=\int e^{\xi z} f(z)\dd z$. Convolving with $-e^{-r|z|}/(2r)$ and integrating $f'$ by parts gives the coefficients of $e^{-rz}$ on the outward side and $e^{rz}$ on the inward side respectively,
\begin{align*}
 O_{jm}&=\frac{UP}{2r}(\sigma q^2j-\kappa qr)M_{\kappa q+r}(f),\\
 I_{jm}&=\frac{UP}{2r}(\sigma q^2j+\kappa qr)M_{\kappa q-r}(f).
\end{align*}
For a desired row choose $l=|j-1|$ on the left and $l=j+1$ on the right. Then the absolute value of the outward prefactor is at least $Pq|U|/2$. This includes the row $j=0$. Prescribe the outward coefficient $-H_{jm}$ and make every other moment of this control zero, including both inward moments.

For example, on the left the rows $j=0$ and $j=2$ both call for
$l=1$. Each of the two profiles has zero outgoing moment in the other
row, so they may be added.

For $l\ge1$ the two masses $r_\pm$ satisfy $r_+^2-r_-^2=4lq^2$. The only possibility for $r_-=0$ is $(l,m)=(1,0)$,
excluded by parity. The four exponents $\kappa q\pm r_+$ and $\kappa q\pm r_-$ are distinct. At the target exponent $\xi_0=\kappa q+r$ the product of its three absolute differences is $8lq^2 r$. For $l=0$ there is just one row and the sole difference is $2r$. In both cases the product stays bounded away from zero as $\mu\to1$.

Take a fixed nonnegative smooth bump of integral one and rescale
it about $d/2$ to radius
\[
              h=\tfrac18\min\{d,(1+q+\sum r_i)^{-1}\},
\]
summing over the affected rows. Denote the rescaled bump of integral
one by $\chi_h$. To prescribe $M_{\xi_0}(f)=m_0$, take
\[
 f=m_0\,
 \frac{\displaystyle\prod_{\xi\ne\xi_0}(\partial_z+\xi)\,\chi_h}
      {\displaystyle M_{\xi_0}(\chi_h)
                 \prod_{\xi\ne\xi_0}(\xi-\xi_0)}.
\]
The products run through the other exponents of this control. Integration by parts verifies all the conditions, including those for rows with a zero prefactor.

Since $M_{\xi_0}(\chi_h)\asymp e^{\xi_0d/2}$, the $C^1$ norm of this entire angular control is bounded by
\[
        C |H_{jm}/U|(d^{-1}+r)^5 e^{-rd/2}.
\]
Indeed $q,p$ lie in a fixed interval about one, and the two
angular indices differ by at most two. The other mass is therefore
at most $Cr$, giving $h^{-1}\lesssim d^{-1}+r$. At most four derivatives fall
on the bump, whose height is $O(h^{-1})$. An angular derivative
costs at most $C(1+r)$ instead of the fourth bump derivative.
The factor $e^{-\kappa qd/2}$ is bounded. Placing the bump in the
middle of the layer thus pays for all differentiations. The number of rows in any mass interval $[n,n+1)$ is at most $C(n+1)$ by covering lattice points by disjoint unit squares in a thickened elliptical annulus. Cauchy--Schwarz gives
\[
 \sum_{j,m} |H_{jm}/U|(d^{-1}+r_{jm})^5e^{-r_{jm}d/2}
 \le E\left(\sum_{j,m}r_{jm}^{-1}(d^{-1}+r_{jm})^{10}e^{-r_{jm}d}\right)^{1/2}
 \le C d^{-11/2} E .
\]
The squared sum is bounded by $C d^{-10}\sum_{n\ge1}(1+nd)^{10}e^{-nd}
\le C d^{-11}$. We use the coarser power $d^{-8}$ in
\eqref{bounds} for both estimates.
Sum the controls, adding profiles at a repeated control frequency. The resulting $\beta$ has the required symmetries and $C^1$ bound. The free inverse on the odd sector and the energy estimate give the second bound in \eqref{bounds}. More explicitly, solve first for a finite set of rows. The $C^1$
convergence of the controls gives convergence of the right sides
in $H^{-1}$ since their support is fixed. The angular gap gives
$H^1$ convergence of the fields, while the trace energy identity
gives convergence of their free tails. This proves \eqref{correction}, with zero field on the entire inward side.

\subsection{Removing the tails}
At step $i$ add a layer of width $d_i=1/(10(i+1)^2)$ to each end. The total added width is bounded independently of $\e$. Keep the original incident wave on the left. On the right retain the actual coefficient of the transmitted cosine, written $c_i e^{-D_0}e^{-\mu(t-D_0)}$ in the original coordinates. Suppose $c_i$ stays in a fixed compact subinterval of $(0,\infty)$. Then $|U|e^{\lambda t_*}$ at either current end $t_*$ is bounded above and below by positive constants independent of $i$ and $\e$. Let $E_i$ be the sum of the two relative trace errors from the preceding subsection.
With $L_i=\sum_{j<i}d_j$ we maintain
\[
 \operatorname{supp}(\gamma_i-1)\subset[-L_i,D_0+L_i]\times\T^2,\qquad
 \|\gamma_i-1\|_\infty\le B_0\e,\qquad c_*/2\le c_i\le 2c^*,
\]
where $0<c_*\le c_0\le c^*$ uniformly in $\e$.

Use \eqref{correction} on both sides, writing $\beta_i,v_i$ for the sums of the two controls and fields. Only the interaction of the new coefficient with the old tail and
its correction survives. With $\gamma_{i+1}=\gamma_i+\beta_i$ we have
\[
 L_{\gamma_{i+1}}(u_i+v_i)=-\divg_\mu F_i,\qquad
 F_i=\beta_i\nabla_\mu(Z_i+v_i)
\]
with the displayed flux on each new layer and $F_i=0$ elsewhere. Here $Z_i$ is the local old tail on the corresponding side. On a new layer $u_i=u_0+Z_i$, and \eqref{correction} cancels
the contribution of $\beta_i\nabla_\mu u_0$. On the old slab both
correction fields vanish. Neither field reaches the other layer. The free trace energy and \eqref{bounds} give
\[
 \norm{e^{\lambda t}F_i}_2\le C d_i^{-16} E_i^2 .
\]
The field $v_i$ also satisfies
$\norm{e^{\lambda t}v_i}_{H^1}\le C\e^{-1/2}d_i^{-8} E_i$.
Indeed on the layers use \eqref{bounds}, and beyond them integrate the outgoing tails. On the right the ratio of weighted to unweighted squared energy in a row is bounded, after removing the weight at the section, by $C r/(r-\lambda)\le C/\e$.

Solve $L_{\gamma_{i+1}}w_i=\divg_\mu F_i$ by \eqref{inverse} and put $u_{i+1}=u_i+v_i+w_i$. Only $w_i$ contributes new errors outside the enlarged interval. It cannot change the left incident wave. The trace bound, with the amplitude in the chosen interval, gives
\begin{equation}
 E_{i+1}+|c_{i+1}-c_i|
       \le C\e^{-1} d_i^{-16} E_i^2 .
 \label{iteration}
\end{equation}
To avoid assuming the next bounds, first compute the trace errors
using the old amplitudes transported to the new endpoints. The
same estimate holds with these denominators, and a change in $c_i$
of less than $c_*/4$ costs at most a factor of two on returning
to the new amplitudes.

Choose $A_0>1$ so large that $C d_i^{-16}\le A_0^{i+1}$ for every
$i$, including this factor of two, and put $z_i=A_0^{i+2}E_i/\e$.
Then \eqref{iteration} gives $z_{i+1}\le z_i^2$.
In fact $z_0\to0$ since $E_0\le C e^{-c/\e}$.
To justify each step by induction, use the bounds
$E_j\le\e A_0^{-j-2}z_0^{2^j}$ through $j=i$. By \eqref{bounds},
\[
 \sum_{j=0}^i\norm{\beta_j}_{C^1}
    \le C\sum_{j=0}^i d_j^{-8}E_j=o(\e).
\]
This includes the proposed change, so the margin in $B_0$ permits
the use of \eqref{inverse} at step $i$. The estimate with old
amplitudes bounds the total change in the transmitted coefficient by
$C\e^{-1}\sum_{j=0}^i d_j^{-16}E_j^2=o(1)$.
Both little-oh bounds are uniform in $i$. Thus $c_{i+1}$ stays in
the prescribed interval, and \eqref{iteration} propagates the
error bound.

The corrections converge in weighted $H^1$ and the coefficients in $C^1$. The weak equation passes to the limit on compact sets. Let $L=\sum_i d_i$. At every fixed section strictly beyond either
limiting end the free tail has norm at most its norm at the current
end. It follows from \eqref{iteration} that the limiting tails vanish
and that $c_i\to c_\infty>0$. Translating $[-L,D_0+L]$ to $[0,D]$
and multiplying by $e^{-L}$ restores the prescribed incident wave
and gives $c_\e=c_\infty e^{-\e L}$. The leading profile has bounded
$H^1$ norm on the slab, and the weighted estimates bound the sum
of the corrections there by a fixed power of $\e^{-1}$.
This proves Lemma~\ref{lem:transition}. \hfill$\square$

\section{Accumulating the transitions}\label{sec:iterate}

Suppose $I(\omega)<\infty$. We work in coordinates $(t,x,y)$ in
$\R^3$ and take the solution independent of the remaining coordinates
when $n>3$. Choose $k_0$ sufficiently large and set
\[
 r_i=k_i^{-1},\qquad \e_i=\omega(r_i),\qquad
 k_{i+1}=k_i(1+\e_i).
\]
Then $k_i\to\infty$, since a finite upper bound would give a positive
lower bound on the relative increments. Write $D_i$ and $c_i$ for
the length and transmission factor in Lemma~\ref{lem:transition} at
$\e_i$. Starting at $t_0=0$, set $t_{i+1}=t_i+D_i/k_i$.
On $[r_{i+1},r_i]$, concavity gives
$\e_i/(1+\e_i)\le\omega\le\e_i$. Hence
\begin{equation}\label{eq:thickness}
 t_{i+1}-t_i\asymp\frac{1}{k_i\e_i}
           \asymp\int_{r_{i+1}}^{r_i}\frac{dr}{\omega(r)^2}.
\end{equation}
In particular $t_i$ has a finite limit $T$, which tends to zero
as the starting frequency tends to infinity.

In slab $i$ use the variables
\[
  \big(k_i(t-t_i),\,k_i x,\,k_{i+1} y\big)
\]
in the transition lemma, interchanging $x,y$ for odd $i$.
The Euclidean divergence equation in these variables is precisely
the scaled equation of the lemma, up to the factor $k_i^2$.
Lift each periodic function to the whole transverse plane. We need
no common period. The last cosine in each slab is the first in the
next one.

Set $a_0=1$, $a_{i+1}=a_i c_i e^{-D_i}$, and multiply the solution
in slab $i$ by $a_i$. At the common face the two values agree and the
$t$-derivative from either side is $-k_{i+1}$ times that value.
The coefficients are one at the face with vanishing first derivatives.
Thus the fluxes agree and the joined coefficient is $C^1$ away
from the limiting plane.
Extend $\gamma$ by one on both sides of $[0,T]$. For $t<0$ use
$e^{-k_0t}\cos(k_0x)$ and for $t\ge T$ put $u=0$.

In a single slab an increment of length $h\le1$ changes $\gamma$ by
at most
\[
              C\e_i\min(1,k_i h)\le C\omega(h).
\]
For two slabs compare each point with the first face encountered
along the segment joining them. Since the coefficient is one on
the faces this costs at most $2C\omega(h)$. The same estimate covers
points outside the slab system and
$\|\gamma-1\|_\infty\le C\omega(1/k_0)$.

It remains to pass through the limiting plane. Since
$D_i\gtrsim 1/\e_i$ and $c_i$ stays bounded,
\[
 |a_i|\le \exp\Big(-c\sum_{j<i}1/\e_j\Big),\qquad
 \log(k_i/k_0)\le\sum_{j<i}\e_j,\qquad
 \e_i^{-1}\le k_i/\omega(1).
\]
For large $k_0$ the first estimate holds from the first slab.
Thus $|a_i|$ times any fixed power of $k_i$ decays at least
geometrically. On a fixed bounded transverse box we need at most
$C k_i k_{i+1}$ periodic cells. The change of variables, its first
derivatives and the slab energy estimate therefore bound the
$H^1$ norm by $C |a_i|k_i^N$ for some fixed $N$.
The norms are summable. In integration by parts through slab $i$
the final value is bounded by $|a_{i+1}|$ and the final flux by
$k_{i+1}|a_{i+1}|$. Both tend to zero. This proves that the
extension belongs to $H^1_{\rm loc}$ and solves \eqref{eq:pde}
across the plane. The incident wave is nonzero, completing the
proof of Theorem~\ref{th:main}.

\section{Two consequences for boundary measurements}\label{sec:apps}

For the applications let $B$ be the unit ball. For each bounded uniformly
positive coefficient $\gamma$ and trace $f\in H^{1/2}(\partial B)$
denote by $u_f$ the weak solution with that trace. The
Dirichlet-to-Neumann map is defined by
\[
 \langle\Lambda_\gamma f,g\rangle
    =\int_B\gamma\nabla u_f\cdot\nabla v,\qquad
               v\in H^1(B),\quad v|_{\partial B}=g.
\]
We use real boundary values.

\subsection{Boundary data that do not detect an interior change}

In the anisotropic problem Daud\'e, Kamran and Nicoleau \cite{DKN}
used Miller's example to obtain identical partial boundary maps on
a toroidal ring. Here the conductivities are scalar and the current
is measured on the whole sphere.

We first record a consequence of the construction needed for both
applications. Fix $0<\alpha<\beta<1/2$. Starting the construction at
frequency $K$ gives a coefficient $a_K$ on $\R^n$, equal to one outside
a longitudinal slab $0<t<T_K$, and a weak solution
$u_K\in H^1_{\mathrm{loc}}(\R^n)$ which has a nonzero incident free wave
for $t<0$ and is zero for $t\ge T_K$. The estimates in the construction give
\[
 \|a_K-1\|_\infty\le C K^{-\beta},\qquad
 [a_K]_{C^{0,\beta}}\le C,\qquad
 T_K\le C K^{2\beta-1}.
\]
In particular,
\begin{equation}
 \|a_K-1\|_{C^{0,\alpha}(\R^n)}
       \le C K^{-(\beta-\alpha)}\longrightarrow0.
 \label{eq:small}
\end{equation}
Indeed, bound an increment by the smaller of $C K^{-\beta}$ and
$C|x-y|^\beta$. The width bound follows by summing \eqref{eq:thickness} with $\omega(r)=r^\beta$.

\begin{proposition}
Let $n\ge3$, $0<\alpha<1/2$, $\varepsilon>0$, and let $\Gamma$ be a
nonempty relatively open subset of the unit sphere. There are scalar
conductivities $\gamma_1,\gamma_2\in C^{0,\alpha}(\overline B)$ such that
\[
 \frac12\le\gamma_1\le\gamma_2\le\frac32,\qquad
 \|\gamma_j-1\|_{C^{0,\alpha}(\overline B)}<\varepsilon,
\]
\[
 0\ne q:=\gamma_2-\gamma_1\in C_c^\infty(B_{1/4}),\quad q\ge0,
\]
and $\Lambda_{\gamma_2}-\Lambda_{\gamma_1}$ has both infinite-dimensional
kernel and infinite rank. Its kernel contains nonzero voltages with
pairwise disjoint supports in $\Gamma$. For every $f$ in their
closed linear span, $\Lambda_\gamma f=\Lambda_{\gamma_1}f$ for
every bounded uniformly positive scalar $\gamma$ equal to $\gamma_1$
outside $B_{1/4}$.
\end{proposition}

\begin{proof}
Choose spherical caps
\[
 C_i=\{x\in B:x\cdot\nu_i>1-h_i\},\qquad 0<h_i<1/8,
\]
with pairwise disjoint closures, whose boundary parts lie in a small
proper subpatch of $\Gamma$ and accumulate at only one boundary point.
Take $h_i\to0$. Reserve two nonempty disjoint boundary patches $W,Z$
away from the caps, with $W\subset\Gamma$. Such caps can be obtained by
choosing boundary centers converging geometrically along a short arc
and making $\sqrt{2h_i}$ smaller than a fixed fraction of their mutual
separations.

In cap $i$ use an orthogonal frame with longitudinal coordinate
$t_i=1-h_i/2-x\cdot\nu_i$, and insert the preceding construction with
$T_{K_i}<h_i/4$. Define $\gamma_1=a_{K_i}$ there and $\gamma_1=1$
elsewhere. Choose every $K_i$ sufficiently large that \eqref{eq:small} is smaller
than a common number $\delta>0$. The coefficient equals one near the
inner planar face of each cap. For points in different caps, compare
each value to the first exit from its cap along their joining segment.
The two distances have sum at most the distance between the points,
so the $\alpha$-H\"older bound costs at most $2^{1-\alpha}$.
The same argument applies to a point outside the caps and proves
continuity at the boundary accumulation point. Thus
$\|\gamma_1-1\|_{C^{0,\alpha}}\le C\delta$.

The corresponding solution $u_i$ on $B$ is zero before reaching the
inner face of $C_i$. Its extension by zero is a weak solution for
$\gamma_1$. Every other coefficient change occurs where its gradient
vanishes. The caps are locally finite in $B$, and each $u_i$ has finite
energy. It is nonzero on the incident free subcap, so Dirichlet
uniqueness implies that its trace $f_i$ is nonzero. The supports of
these traces are pairwise disjoint and lie in $\Gamma$.

Choose a nonnegative nonzero $q\in C_c^\infty(B_{1/4})$ sufficiently
small and put $\gamma_2=\gamma_1+q$. The choices of $\delta$ and $q$
give the claimed bounds. Since $\nabla u_i=0$ in $B_{1/4}$, the same
solution and the same flux field serve any bounded uniformly positive
coefficient agreeing with $\gamma_1$ outside that ball. The entire
boundary responses therefore agree on every $f_i$, and by continuity
on their closed linear span.

For infinite rank, let $u_j$ solve the Dirichlet problem for $\gamma_j$
with trace $f$. The Dirichlet variational principle gives the identity
\[
 \langle(\Lambda_{\gamma_2}-\Lambda_{\gamma_1})f,f\rangle
 =\int_B q|\nabla u_2|^2
   +\int_B\gamma_1|\nabla(u_2-u_1)|^2.
\]
If this vanishes, then $u_2=u_1$ and $u_1$ is constant on a ball where
$q>0$. By local finiteness of the caps in $B$, the convex set
\[
 F=\{x\in B:x\cdot\nu_i<1-h_i\text{ for every }i\}
\]
is open. It contains $B_{7/8}$, meets $W$ and $Z$ at the boundary, and has
$\gamma_1=1$. Harmonic continuation makes $u_1$ constant on $F$.
If $f$ is supported in $W$, its zero trace on $Z$ forces this constant
to be zero, and hence $f=0$. The difference of the DN maps is therefore
injective on the infinite-dimensional space $C_c^\infty(W)$ and has
infinite rank.
\end{proof}

The conductivities agree in an outer collar. Their common
coefficient need not be constant there. 
For two distinct ordered half-H\"older conductivities, every
nonconstant voltage gives different powers. Indeed, equality in the
energy identity would make the solution constant on a ball of positive
contrast, and then everywhere by Theorem~\ref{th:main}.
In fact it suffices that one of the two conductivities be locally
half-H\"older and the other bounded and uniformly positive
\cite[Corollary~7.4]{Liu}. The example above shows that the exponent
$1/2$ is sharp even when the contrast is smooth.

\subsection{Failure of approximation on a topological ball}

Runge approximation asks whether solutions on a smaller domain can
be approximated there by solutions on a larger one. The usual duality
argument uses unique continuation in the intervening region
\cite[Theorem~1]{RS}. We construct a nonzero functional witnessing
failure of this approximation.

\begin{proposition}\label{prop:cup}
For every $n\ge3$, $0<\alpha<1/2$, and $\varepsilon>0$, there are a
uniformly positive scalar $\gamma\in C^{0,\alpha}(\overline B)$,
a smooth domain $D\Subset B$ diffeomorphic to a ball, and a
$\gamma$-harmonic function $v$ on a neighborhood of $\overline D$,
such that
\[
 \|\gamma-1\|_{C^{0,\alpha}(\overline B)}<\varepsilon,
 \qquad \gamma=1\text{ near }\partial B,
\]
$B\setminus\overline D$ is connected, and $v$ is not an $L^2(D)$
limit of $\gamma$-harmonic functions in $H^1_{\rm loc}(B)$.
\end{proposition}

\begin{proof}
Choose a smooth domain $D_0\Subset B$ in the shape of a cup
as in Figure~\ref{fig:cup}.
For instance, indent the top face of a rounded cylinder by a smooth
radial graph, leaving the rim and the bottom fixed. A vertical
deformation of the cylinder gives this indentation. It is diffeomorphic to
a ball and has connected exterior $E_0=B\setminus\overline{D_0}$.
Its exterior pocket has side and bottom walls in $\partial D_0$ and
one open mouth. Place the thin slab of \eqref{eq:small} inside the pocket, with
an incident free region below it and the mouth strictly above its
accumulating end. The cup and a positive margin at the mouth can be
fixed before taking $K$ large. Put $w=u_K$ in the pocket and $w=0$
in the rest of $E_0$. This is a nonzero $H^1(E_0)$ weak solution.
The only gluing interface in $E_0$ lies in an open region where
$u_K=0$. In particular $w=0$ near $\partial B$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.93cm,y=.93cm,font=\footnotesize,>={Stealth[length=5pt]}]
\draw (0,0) circle (3.3);
\node at (-2.05,2.25) {$B$};
\node at (0,-2.75) {$\gamma=1$ near $\partial B$};
\begin{scope}
\clip[rounded corners=7pt] (-1.0,2.2)--(-1.0,-0.9)--(1.0,-0.9)--(1.0,2.2)--cycle;
\fill[black!30] (-1.0,-0.9) rectangle (1.0,0.10);
\fill[black!72] (-1.0,0.10) rectangle (1.0,0.30);
\end{scope}
\filldraw[fill=black!12,rounded corners=7pt]
  (-1.9,1.5)--(-1.0,1.5)--(-1.0,-0.9)--(1.0,-0.9)--(1.0,1.5)--(1.9,1.5)
  --(1.9,-1.9)--(-1.9,-1.9)--cycle;
\draw[densely dashed,rounded corners=9pt]
  (-2.07,1.67)--(-0.83,1.67)--(-0.83,-0.73)--(0.83,-0.73)--(0.83,1.67)--(2.07,1.67)
  --(2.07,-2.07)--(-2.07,-2.07)--cycle;
\node at (0,-1.4) {$D_0$};
\node[anchor=west] at (2.08,-1.6) {$\partial D$};
\node at (0,-0.36) {$w=u_K$};
\node at (0,0.9) {$w=0$};
\node at (0,2.75) {$w=0$};
\draw[<->] (-0.8,1.85)--(0.8,1.85) node[midway,above] {mouth};
\draw[->] (3.75,0.20)--(1.04,0.20);
\node[anchor=west] at (3.75,0.20) {slab $0<t<T_K$, where $\gamma=a_K$};
\draw[->] (3.75,1.45)--(2.55,1.2);
\node[anchor=west] at (3.75,1.45) {$E_0=B\setminus\overline{D_0}$};
\draw[->] (-2.75,-0.35)--(-2.75,0.65) node[above] {$t$};
\end{tikzpicture}
\caption{A section of the cup $D_0$ and the larger domain $D$
(dashed boundary). The pocket opens into the rest of $E_0$ above
the slab, where $w$ already vanishes. The walls of the pocket
belong to $\partial D_0$.}
\label{fig:cup}
\end{figure}

Take a fixed $\chi\in C_c^\infty(B)$, equal to one on a neighborhood
of the pocket closure, with $0\le\chi\le1$, and define
$\gamma=1+\chi(a_K-1)$ on all of $B$. This retains the equation for
$w$, gives $\gamma=1$ near $\partial B$, and gives the prescribed
smallness by \eqref{eq:small} after increasing $K$. The trace
$h=w|_{\partial D_0}$ is nonzero, since otherwise coercivity for the
zero Dirichlet problem on $E_0$ would give $w=0$.

Let $\widetilde w$ be the $\gamma$-harmonic extension of $h$ into $D_0$, and
let $\widehat w\in H^1_0(B)$ equal $\widetilde w$ in $D_0$ and $w$
in $E_0$. Write $C:H^{1/2}(\partial D_0)\to H^{-1/2}(\partial D_0)$
for the inner DN block of $E_0$ with zero outer Dirichlet data,
using the shell's outward normal. For a $\gamma$-harmonic function $v$ near
$\overline{D_0}$ define
\[
 \ell(v)=\int_{D_0}\gamma\nabla\widetilde w\cdot\nabla v
          +\langle Ch,v|_{\partial D_0}\rangle.
\]
If $D_0\Subset D\Subset B$, interior Caccioppoli and the trace theorem
give $|\ell(v)|\le C_D\|v\|_{L^2(D)}$ for weak solutions in $D$.
Equivalently, for $\eta\in C_c^\infty(D)$ equal to one near
$\overline{D_0}$,
\[
 \ell(v)=\int_{D_0}\gamma\nabla\widetilde w\cdot\nabla v
       +\int_{E_0}\gamma\nabla w\cdot\nabla(\eta v).
\]
For a global solution $u$ the second term equals
$\int_{E_0}\gamma\nabla w\cdot\nabla u$. To see this, test the shell
equation with $\zeta(1-\eta)u$, where $\zeta$ vanishes near
$\partial B$ and equals one wherever $\nabla w\ne0$.
Since $\widehat w$ is compactly supported in $B$, we may test even a
local $H^1$ solution on $B$ against it. Thus
$\ell(u)=\int_B\gamma\nabla\widehat w\cdot\nabla u=0$.

It remains to find a local solution on which $\ell$ is nonzero.
Let $D_j$ be nested smooth outer parallel neighborhoods decreasing
to $\overline{D_0}$. For sufficiently small thickness they remain
diffeomorphic to $D_0$, have connected complement, and leave the
pocket mouth open. Let $v_j$ minimize the Dirichlet energy in $D_j$
with boundary value $w|_{\partial D_j}$, put
$W_j=\widehat w|_{D_j}$, and extend
$g_j=v_j-W_j\in H^1_0(D_j)$ by zero to $B$. Orthogonality gives
\[
 \int_{D_j}\gamma|\nabla g_j|^2
 =\int_{D_j}\gamma|\nabla W_j|^2
       -\int_{D_j}\gamma|\nabla v_j|^2.
\]
The first term on the right tends to
$M=\int_{D_0}\gamma|\nabla\widetilde w|^2$. The zero extensions
of $g_j$ are bounded in $H^1_0(B)$ by this identity and Poincar\'e's
inequality. Any weak limit $g$ is supported in $\overline{D_0}$,
so $g\in H^1_0(D_0)$. Lower semicontinuity and minimality give
\[
 M\le\int_{D_0}\gamma|\nabla(\widetilde w+g)|^2
   \le\liminf_j\int_{D_j}\gamma|\nabla v_j|^2
   \le\limsup_j\int_{D_j}\gamma|\nabla v_j|^2\le M.
\]
The energy identity and the fixed outer Poincar\'e inequality now
imply $g_j\to0$ strongly in $H^1_0(B)$. Hence
$v_j\to\widetilde w$ in $H^1(D_0)$ and their traces converge in
$H^{1/2}(\partial D_0)$. It follows that
\[
 \ell(v_j)\longrightarrow
 \int_{D_0}\gamma|\nabla\widetilde w|^2
       +\int_{E_0}\gamma|\nabla w|^2>0.
\]
Fix such a $j$ and choose an intermediate smooth parallel neighborhood
$D_0\Subset D\Subset D_j$. The function $v_j$ is $\gamma$-harmonic on a
neighborhood of $\overline D$. Since $\ell$ is $L^2(D)$-continuous
on $\gamma$-harmonic functions and annihilates every global solution,
it excludes the asserted approximation.
\end{proof}

\section{Concluding remarks}
The proof for a divergent integral uses \eqref{eq:modulus-upper-scaling}
only to keep the Carleman slope bounded as the inner radius tends to
zero at fixed $\tau$. The example at the end of Section~\ref{sec:positive} shows where this argument stops. Does divergence alone imply strong unique continuation for
every concave modulus?

The domain in the last proposition has a pocket in its exterior.
Can Runge approximation fail for two concentric balls?
A related question concerns the full boundary map. Can two distinct
uniformly positive $C^{0,\alpha}$ conductivities on a three-dimensional
ball, for some $0<\alpha<1/2$,
give the same current for every voltage? In the cap construction a
whole subspace of voltages fails to detect the central change, yet
every nonzero voltage supported on the free patch detects it.

\section*{AI statement}
GPT-6.2 Astra, Claude Fable 5.2 and Gemini 4 Neon assisted with
proof development, exposition and mathematical review.
The author takes full responsibility for all mathematical results and the contents of this manuscript.

\end{document}